\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm,top=26mm,bottom=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,pdfusetitle]{hyperref}

\theoremstyle{remark}

\newcommand{\F}{\mathcal F}

\newcommand{\E}{\mathbb E}

\author{Andres Aguilera\\[2pt]{\small Independent Researcher \quad $\cdot$ \quad \href{https://orcid.org/0009-0006-3160-0684}{ORCID 0009-0006-3160-0684}}}
\date{}
\hypersetup{pdfauthor={Andres Aguilera}}

\newcommand{\minor}[1]{\par\medskip\noindent\textbf{#1}\enspace}
\newcommand{\eqn}[1]{\textup{(#1)}}

\title{Full-axis monotonicity for union-closed families}
\begin{document}
\maketitle
\begin{abstract}
For a finite nonempty union-closed family, we prove that the logarithm of its size generating function divided by the logarithm of one plus the variable is nondecreasing on the entire positive axis. The increase is strict unless the family is a power set. This answers Conjectures 5.3 and 5.4 of Shize Ren. We also prove a weighted multivariate extension and a quantitative derivative bound. The general union-closed sets conjecture remains open.
\end{abstract}

\noindent
For a nonempty union-closed family $\F\subseteq 2^I$ on a finite ground
set, put $Z(t)=\sum_{A\in\F}t^{|A|}$. We prove that
\[
             \lambda\longmapsto
     \frac{\ln Z(e^\lambda)}{\ln(1+e^\lambda)}
                                                                   \tag{1}
\]
is increasing on the entire real line. It is strictly increasing unless
$\F=2^S$ for some $S\subseteq I$. In particular,
\[
 Z(t)\ \begin{cases}
  \le |\F|^{\log_2(1+t)}&\text{if }0<t<1,\\
  \ge |\F|^{\log_2(1+t)}&\text{if }t>1,
 \end{cases}                                                       \tag{2}
\]
with equality in either range precisely for such cubes.

These conclusions answer Conjectures 5.3 and 5.4 of Ren \cite{R}.
The upper bound in \eqn{2} follows already from Theorem 1 of
Aguilera \cite{A} for the uniform law with no prescribed coordinates.
The encoding used in that proof gives a direct argument for strict
monotonicity, including unequal fields and a weight on the members.
We give the argument in full and then quantify the derivative. The general conjecture of Frankl remains open.
\medskip

\section{A weighted statement}
\noindent
Choose $a_i>0$ independently for $i\in I$. Let $w\colon\F\to(0,\infty)$
be increasing under inclusion, in the weak sense. For $s>0$ put
\[
 Z_s=\sum_{A\in\F} w(A)^s\prod_{i\in A}(e^{s a_i}-1),
 \qquad \mathcal L(s)=\frac{\ln Z_s}{s}.
\]

\noindent\textbf{Theorem.}
\emph{The derivative of $\mathcal L$ is positive at every $s>0$ unless
$\F=2^S$ for some $S\subseteq I$ and $w$ is constant. In the exceptional
case $\mathcal L(s)=\ln w(\varnothing)+\sum_{i\in S}a_i$.}

To recover \eqn{1}, take $a_i=1$, $w=1$ and
$s=\ln(1+e^\lambda)$. Comparing with $\lambda=0$ gives \eqn{2}. More
generally set $a_i=\ln(1+t_i)$ for arbitrary $t_i>0$. Comparing with $s=1$
gives, for $s>1$,
\[
 \sum_{A\in\F} w(A)^s\prod_{i\in A}\big((1+t_i)^s-1\big)
           \ \ge\ \left(\sum_{A\in\F} w(A)\prod_{i\in A}t_i\right)^s.
                                                                   \tag{3}
\]
For $0<s<1$ the inequality reverses. There is no lower bound of one on
the parameters $t_i$. The same equality classification applies.

\section{A single increasing function for every parameter}
\noindent
Let $V$ be the family of sets containing some member of $\F$. For $y\in V$
the union $\pi(y)$ of the members contained in $y$ belongs to $\F$ and
is the largest such member. Fix an order on $I$ and put
\[
 G(y)=\{i:i\in\pi(y_{<i}\cup\{i\}\cup\pi(y)_{>i})\}.
\]
The test set contains $\pi(y)$, so the projection is defined. Both maps
$\pi,G$ are increasing. Moreover
\[
                              \pi(y)=y\cap G(y).                     \tag{4}
\]
A bit in $\pi(y)$ passes the test. Conversely, for $i\in y$ the test set
is contained in $y$, so passing the test implies $i\in\pi(y)$.

Let $\mu_s$ be the product law of bits with probabilities
$\rho_i=1-e^{-s a_i}$ of being one. Define $f=0$ off $V$ and set
\[
       f(y)=w(\pi(y))\exp\left(\sum_{i\in G(y)}a_i\right)
                    \quad(y\in V).
\]
This is an increasing function independent of $s$. We claim that
\[
                          Z_s=\E_{\mu_s} f^s .                       \tag{5}
\]

\minor{Proof of the identity.}
Choose $X\in\F$ with probabilities proportional to the summands in $Z_s$.
In order, generate $Y_i$ by testing membership of $i$ in
$\pi(Y_{<i}\cup\{i\}\cup X_{>i})$. On success set $Y_i=X_i$.
Otherwise $X_i=0$ and we use a fresh Bernoulli bit of mean $\rho_i$.

Throughout this procedure the generated prefix together with the original
suffix has projection $X$. Indeed, adding a missing bit can enlarge the
projection only if a new member using that bit becomes available. The
test rules this out whenever a coin is used. Conversely every $y\in V$
is attainable from $x=\pi(y)$. Each required addition $i\in y\setminus x$
fails its test by \eqn{4}, and every other bit can take the required value.
The successful tests on that path are exactly $G(y)$.

At a coin position $x_i=0$, so the generated bit supplies the entire
product probability at that position. At a copied position $x_i=y_i$,
the ratio of the original factor $(e^{s a_i}-1)^{x_i}$ to the product
probability of $y_i$ is $e^{s a_i}$ for either bit. Thus the output law is
\[
                   \nu_s(y)=\mu_s(y)f(y)^s/Z_s,
\]
which proves \eqn{5} by summation.

\minor{Power means.}
For $0<s<r$, Jensen's inequality for the power $r/s$ and the increasing
coupling of the product laws give
\[
 Z_s^{1/s}=(\E_{\mu_s} f^s)^{1/s}
       \ \le\ (\E_{\mu_s} f^r)^{1/r}
       \ \le\ (\E_{\mu_r} f^r)^{1/r}=Z_r^{1/r}.
\]
The first inequality is strict unless $f$ is constant on the entire cube,
since $\mu_s$ has full support. This proves monotonicity at once.

\section{Strictness and a quantitative derivative}
\noindent
If $f$ is constant it is positive, so $V=2^I$. Both positive factors
defining $f$ are increasing. Comparing the empty set and $I$ shows that
each factor is constant. The sets $G(y)$ are nested along inclusions and
all $a_i$ are positive, so $G$ is a fixed set $S$. By \eqn{4} and the fact
that $\pi$ maps onto $\F$, we get $\F=2^S$ and $w$ constant. Conversely,
summing the products on this cube gives the exceptional value in the theorem.

\minor{An exact identity.}
Write $m_i=\nu_s(Y_i=1)$ and $\ell_i=s a_i$. Differentiating \eqn{5}
on the support of $f$ gives
\[
 s^2\mathcal L'(s)=D(\nu_s\Vert\mu_s)
                     +\sum_{i\in I}\frac{\ell_i}{\rho_i}(m_i-\rho_i).
                                                                   \tag{6}
\]
Indeed, $s\,\E_{\nu_s}\ln f-\ln Z_s$ is the divergence in nats, and
$\partial_s\ln\mu_s(y)=\sum_i a_i(y_i-\rho_i)/\rho_i$.
Every conditional probability of a one under $\nu_s$, given any selection
of other bits, is at least $\rho_i$ on histories of positive mass. This
follows by comparing the two sections of the increasing density $f^s/Z_s$
and summing over the unrevealed bits. In particular every summand in
\eqn{6} is nonnegative. The divergence is positive unless $f$ is constant.

\minor{A lower bound.}
For $I\ne\varnothing$ define
\[
 b_s=\min_{i\in I}\frac{(1-\rho_i)\ell_i}{\rho_i\,\ln(1/\rho_i)}>0 .
\]
Then
\[
 s^2\mathcal L'(s)\ \ge\ (1+b_s)D(\nu_s\Vert\mu_s)
       \ \ge\ (1+b_s)\ln\frac1{\mu_s(V)} .                           \tag{7}
\]
To see this, use the divergence chain rule in any order. If $u$ is a
conditional forecast under $\nu_s$, convexity in the first argument
bounds the Bernoulli divergence $D(u\Vert\rho_i)$ by the chord
$(u-\rho_i)\ln(1/\rho_i)/(1-\rho_i)$ on $[\rho_i,1]$. Averaging and
summing proves the first inequality from \eqn{6}. Conditioning $\mu_s$
on $V$ proves the second. This completes the proof.\hfill$\square$

\minor{Scope.}
The result concerns the sum of the weights across the family. It leaves
open the existence of an element in at least half the members.
\paragraph{Acknowledgment and license.}
OpenAI Codex assisted with the mathematical arguments, verification programs and writing.
The text was generated primarily with AI. The author takes responsibility
for the paper. This work is distributed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\begingroup
\raggedright

\endgroup

\begin{thebibliography}{A}
\setlength{\itemsep}{2pt}
\bibitem[A]{A} Andres Aguilera. \emph{Laplace bounds for monotone laws, directed
boundary transport, and two-thirds thresholds for union-closed families}.
29 December 2026.
\href{https://doi.org/10.5281/zenodo.25735953}{Zenodo 25735953}.
\bibitem[R]{R} Shize Ren. \emph{Cube-Sharp Exponential Moments, Multivariate Flows,
and Vector-Gibbs Tilting for Union-Closed Families}.
30 December 2026.
\href{https://doi.org/10.5281/zenodo.25784760}{Zenodo 25784760}.
\end{thebibliography}
\end{document}